\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.93]{helvet}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=1in,top=0.94in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{15515A}
\definecolor{muted}{HTML}{42545D}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdfauthor={Joshua Wicoff},pdfsubject={Open Inquiry, preprint v1.0, 26 December 2026},
pdftitle={The minimum order of a weighted (1, 4, 10)-cage is 48}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\sect}[1]{\par\addvspace{9pt}{\large\sffamily\bfseries\color{ink}#1\par}\nobreak}

\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{12}{12}{9}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{20}{20}{12}{9}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{The minimum order of a weighted (1, 4, 10)-cage is 48}{title}
{\sffamily\bfseries\fontsize{20}{23}\selectfont\color{ink}The minimum order of a weighted\\(1, 4, 10)-cage is 48\par}
\vspace{3pt}
{\sffamily\textbf{Joshua Wicoff}\quad Independent Researcher\quad
\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par}
{\color{ink}\rule{\linewidth}{0.65pt}}\par
\textbf{Abstract.} We determine the minimum order of a weighted cage with one light and four heavy edges at each vertex and weighted girth ten. The minimum is 48, even if the graph must be bipartite. We construct two minimizers that remain nonisomorphic after the weights are forgotten. For the lower bound we contract the light edges and apply Jin's theorem to the resulting triangle-free graph. Counting intersections of heavy neighborhoods leaves nine cases. A second count excludes four, and five integer substitutions in a quadratic inequality exclude the rest.

\sect{1. Statement and context}

We work with finite nonempty simple undirected graphs. Each vertex has one edge of weight one and four of weight two. The edges of weight one form a perfect matching. Call the edges of weights one and two light and heavy, respectively. The weight of a cycle is the sum of its edge weights. Weighted girth is the minimum over all cycles. Following Araujo-Pardo, De la Cruz, Matamala and Piza\~na [1], write $n(1,4,10)$ for the minimum order subject to the stated degrees and weighted girth exactly ten. Use a superscript $B$ for the bipartite restriction.

\textbf{Theorem.} We have $n(1,4,10)=n^{\mathrm B}(1,4,10)=48$. There are at least two minimizers even up to unweighted isomorphism.

The counting argument of [1, Theorem 4.1] gives 42 as a lower bound. Table 6 in the author version of [1] gives 16 and 28 at heavy degrees two and three. The accompanying data [4] have no entry at heavy degree four and girth ten. Our lower bound of 48 at degree four applies whenever the weighted girth is at least ten. We first give the examples, then prove the lower bound. The proof requires no computer search.

\sect{2. Two examples}

For $h$ equal to 9 or 11 use points and lines indexed by the residues modulo 24. Join line $j$ to the points of $j+\{0,1,3,h,20\}$. Match point $x$ to line $x$ when $x$ is even and line $x+4$ when $x$ is odd. These edges are light. All others are heavy. The matching permutes the line indices and uses allowed offsets 0 and 20. Multiplication of the offsets by 11 modulo 24 gives the two classical five-mark Golomb rulers [5, Table 2.2]. The parity rule above determines the light edges. Consecutive points share a line, so the graph is connected.

Each five-set has twenty distinct ordered nonzero differences. Thus two points share at most one line, excluding four-cycles. The omitted nonzero differences are $\pm 10$ and 12 for $h=9$ and $\pm 6$ and 12 for $h=11$. On either side, join two vertices when they have no common neighbor. This auxiliary graph has respectively two and six connected components by the subgroup generated by the omitted differences. A connected bipartite graph determines its parts up to exchange. The examples are therefore nonisomorphic even after the weights are forgotten.

In a cycle of length at least eight at most half the edges are light, so its weight is at least twelve. A hexagon can have weight below ten only if it alternates between light and heavy edges. From a point, pass through its matched line to a different point. The possible increments are $\{1,3,h,20\}$ at an even point and $\{4,5,7,h+4\}$ at an odd one.

For a three-step return, either all increments are even, giving sum 60 or 12, or two increments are odd, starting once at each parity. The two odd increments sum to one of 6,8,10,14,16,22 for $h=9$ or 6,8,10,16,18,26 for $h=11$. Adding 4 or 20 never gives zero modulo 24. This excludes alternating hexagons. The cycle through point 0, line 0, point 1, line 1, point 4 and line 4 in that order has weights 1,2,2,2,1,2. Both examples have weighted girth ten.

\sect{3. Heavy neighborhoods of matched pairs}

Suppose the weighted girth is at least ten. Contract the matching to obtain $Q$ of order $m$. A loop is impossible by simplicity. Two heavy edges between the same two pairs lift to a cycle using two heavy and at most two light edges. A triangle lifts to three heavy and at most three light edges. Hence $Q$ is simple, triangle-free and 8-regular. Identify $Q$ with its adjacency matrix.

For a contracted vertex $u$ let $R_{u}$ consist of the original vertices reached by a single heavy step from either endpoint. These are eight vertices, one in each neighboring pair. An original vertex belongs to four such sets. If $u$ and $v$ are adjacent, their sets are disjoint by triangle-freeness. For any two different $u$ and $v$, at most two original vertices lie in both sets. Indeed, three such vertices lie in three different intermediate pairs. Each would give a heavy two-step path from a member of $u$ to a member of $v$. Two paths would end at the same member of $v$. Joining their starts by the matching edge if needed gives a cycle of weight at most nine.

Thus for each $u$ the total intersection with the other sets is $8\cdot 3 = 24$, spread over at most $m-9$ sets, each contributing at most two. This gives $m \ge  21$. Write $e = m-21$. For distinct nonadjacent $u$,$v$ put $D_{uv} = 2-|R_{u} \cap  R_{v}|$ and set $D$ to zero elsewhere. Every row sums to $2e$, since $2(m-9)-24 = 2(m-21)$. In particular each pair without an edge or a common quotient neighbor costs two units in both corresponding rows.

Let $W$ have columns the indicators of $R_{u}$. Write $J$ for the all-ones matrix. The Gram matrix of $W$ is $6I + 2J - 2Q - D$. Summing the two entries of $Wy$ within each matched pair gives $Qy$. Thus $\Vert Qy\Vert ^{2} \le  2\Vert Wy\Vert ^{2}$. For any collection $P$ of distinct unordered pairs with $D_{uv} = 2$, expansion gives the following identity and bound.

\[
\begin{aligned}
y^T(D+2eI)y &= \sum_{u<v}D_{uv}(y_u+y_v)^2,\\
\|Qy\|^2 &\le (12+4e)\|y\|^2+4(\textstyle\sum y_u)^2\\
&\quad -4y^TQy-4\sum_{\{u,v\}\in P}(y_u+y_v)^2 .
\end{aligned}
\]

\sect{4. Possible class sizes}

Jin's theorem [2], in the formulation of [3, Theorem A], says that for $1 \le  k \le  9$ a triangle-free graph on $m$ vertices with minimum degree strictly greater than $(k+1)m/(3k+2)$ admits an edge-preserving map to the Andr\'asfai graph $A_{k}$. On $n = 3k-1$ residues the graph $A_{k}$ joins two labels if their difference modulo $n$ lies between $k$ and $2k-1$, inclusive. In particular $A_{1} = K_{2}$. The neighbors form an independent interval of $k$ labels. Suppose henceforth that $m \le  23$. Since $8\cdot 26 = 208 > 9\cdot 23$, the theorem gives a homomorphism from $Q$ to $A_{8}$.

Choose the least $k$ for which $Q$ maps to $A_{k}$. A bipartite $Q$ would have equally large parts by regularity. Opposite unit signs on the two parts in the inequality with $P$ empty give $64 \le  44+4e$, impossible. So $k \ge  2$. The map is onto by the deletion lemma of Durocher, Gunderson, Li and Skala [6, Lemma 2.1]. We include the short verification. If 0 is missed after a rotation, send the remaining labels $i$ to $i-1-\lfloor i/k\rfloor$. Positive edge differences shrink by one or two. At difference $k$ they shrink by one, at $2k-1$ by two because the smaller index lies in 1 through $k-1$. The resulting map lands in $A_{k-1}$, including the map $1,2 \mapsto  0$ and $3,4 \mapsto  1$ for $k = 2$.

All labels below are cyclic modulo $n$. Let $a_{i}$ be the class size and $N_{i} = \{i+k,\ldots ,i+2k-1\}$. Put $d_{i} = \sum _{j\in N_i} a_{j} - 8$. Each vertex in class $i$ misses $d_{i}$ vertices in the allowed classes. A missing pair has no common neighbor since $A_{k}$ is triangle-free. Each missing pair contributes two to the corresponding row of $D$. Therefore $0 \le  d_{i} \le  e$. Summing all intervals, then the three intervals at $i-k$, $i$, $i+k$, gives

\[
\sum_i d_i=8-(24-m)k,\qquad a_i=24-m+d_{i-k}+d_i+d_{i+k}.
\]

The three intervals run consecutively from $i$ to $i+3k-1$, counting just $i$ twice. The identities exclude $m = 21$ since then $8-3k$ would vanish.

\textbf{Size restriction.} For $t$ vertices of a class the union of their $R$ sets has size at least $8t-t(t-1)$, by subtracting all pairwise intersections and using \S{}3. It fits in $2(8+d_{i})$ original vertices. For $d_{i}=0$ use $t = 3$ to get $18 > 16$. For $d_{i}=1$ use $t = 4$ to get $20 > 18$. Hence $a_{i} \le  2+d_{i}$ whenever $d_{i} \le  1$.

For $m = 22$ the formula now forces $d_{i-k} + d_{i+k} = 0$ everywhere. Only $k = 4$ with all classes of size two remains. For $m = 23$, a value $d_{j}=2$ would force $d_{j+k}=2$ by applying the restriction at $j+k$. Iteration visits every label since $k$ is coprime to $3k-1$. All entries equal to two contradict the sum. Thus all $d$ are binary and $d_{i-k} + d_{i+k} \le  1$.

Let $T$ be the support of $d$ for $m = 23$. Its size is $8-k$ and no two members differ by $2k$. Summing the last inequality gives $2(8-k) \le  3k-1$, so $k \ge  4$. Each class in $T$ has size two or three. Missing edges join classes in $T$, with $a_{i}$ such edges incident to class $i$. A singleton support is impossible. Three support labels would have to form a path in $A_{k}$, since there can be neither an isolated label nor a triangle. The middle class can supply at most three edges while the ends require at least four. This excludes $k = 7$ and 5.

For $k = 6$ the two labels must be adjacent in $A_{6}$, giving cyclic distances 6, 7, 8. For $k = 8$ the support is empty. For $k = 4$ read the four labels in steps of 8 modulo 11. The four cyclic gaps are at least two and sum to eleven. Subtracting two from each gap distributes three units. The possibilities are a single three, a two and a one adjacent or opposite, or three ones. Translation and reflection in this order are also translation and reflection of the original labels. The following four representatives exhaust the cases.

\begin{center}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Support $T$ in ordinary labels & Gaps in step-8 order \\
\midrule
$0, 4, 9, 10$ & $4, 2, 2, 3$ \\
$1, 2, 6, 7$ & $2, 2, 2, 5$ \\
$1, 5, 6, 10$ & $2, 3, 2, 4$ \\
$3, 5, 7, 9$ & $3, 3, 2, 3$ \\
\bottomrule\end{tabular}\end{center}

\sect{5. Four exclusions by a second count}

Whenever $a_{i}=3$ here, $d_{i}=1$. The three $R$ sets cover at least 18 vertices, hence all 18 vertices in the nine allowed matched pairs. For any vertex of $Q$ in another class $j$, its $R$ set meets each of these three sets in at most two vertices, hence their union in at most six. It must therefore reach at least two distinct matched pairs outside the allowed classes for $i$. In the following four cases the only new class has size one, a contradiction. The indices in the last two columns can be checked just by shifting an interval by one.

\begin{center}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rlll@{}}
\toprule
$k$ & $T$ & $i,j$ & Sole label in $N_j\setminus N_i$ \\
\midrule
$4$ & $0, 4, 9, 10$ & $4, 5$ & $1$ \\
$4$ & $1, 5, 6, 10$ & $1, 0$ & $4$ \\
$4$ & $3, 5, 7, 9$ & $3, 2$ & $6$ \\
$6$ & $7, 13$ & $7, 6$ & $12$ \\
\bottomrule\end{tabular}\end{center}

\sect{6. Five integer tests}

Set $y$ equal to $x_{i}$ on class $i$. Take $P$ to be all missing edges between allowed classes. Let $M = \max_{i} |x_{i}|$ and $s_{i} = \sum _{j\in N_i} a_{j}x_{j}$. Adding the sum over $P$ of the squared endpoint sums to $y^{T}Qy$ restores every omitted cross term and adds $\sum _{i} a_{i}d_{i}x_{i}^{2}$. On each vertex of class $i$ the difference between $Qy$ and $s_{i}$ has absolute value at most $Md_{i}$. Hence the inequality in Section 3 requires the following bounds.

\[
\begin{aligned}
A &= \sum_i (12+4e-4d_i)a_ix_i^2, & \mu &=\sum_i a_ix_i,\\
C &= \sum_i a_ix_is_i, & R &=\sum_i a_i\max(0,|s_i|-Md_i)^2,\\
0 &\le A+4\mu^2-4C-R .
\end{aligned}
\]

Use exactly the vectors below, beginning at index zero. No shifts are required. For $k = 8$ the vector consists of one zero followed by two copies of the same eleven entries.

{\small\begin{verbatim}
k = 4    1  0 -1 -1  0  1  1  0 -1 -1  1
k = 6    1  1  0 -1 -1 -1 -1  1  1  1  1  0 -1 -1 -1  0  1
k = 8    0  1  2  2  2  1  0 -1 -2 -2 -2 -1
            1  2  2  2  1  0 -1 -2 -2 -2 -1
\end{verbatim}}

\begin{center}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
$m,k$ & $T$ & $A$ & $\mu$ & $C$ & $R$ & Bound \\
\midrule
$22, 4$ & $\varnothing$ & $256$ & $0$ & $40$ & $128$ & $-32$ \\
$23, 4$ & $1, 2, 6, 7$ & $336$ & $0$ & $46$ & $168$ & $-16$ \\
$23, 6$ & $7, 14$ & $384$ & $0$ & $54$ & $196$ & $-28$ \\
$23, 6$ & $7, 15$ & $372$ & $1$ & $54$ & $184$ & $-24$ \\
$23, 8$ & $\varnothing$ & $1120$ & $0$ & $164$ & $510$ & $-46$ \\
\bottomrule\end{tabular}\end{center}

Each of the five bounds is negative, a contradiction. Hence $m \ge  24$ and the graph has at least 48 vertices. The two bipartite examples in \S{}2 attain this bound, proving the theorem.

\clearpage

\sect{References and scope}

{\small
[1] G. Araujo-Pardo, C. De la Cruz, M. Matamala and M. A. Piza\~na. \href{https://doi.org/10.1016/j.dam.2025.12.047}{Weighted cages}. \emph{Discrete Applied Mathematics} 384 (2026), 293--308. The numbering here follows the \href{https://xamanek.izt.uam.mx/map/papers/wcages14.pdf}{author version}.

[2] G. Jin. \href{https://doi.org/10.1017/S0963548300000845}{Triangle-free graphs with high minimal degrees}. \emph{Combinatorics, Probability and Computing} 2 (1993), 479--490.

[3] V. Nikiforov. \href{https://arxiv.org/pdf/1001.2070\#page=2}{Chromatic number and minimum degree of $K_r$-free graphs}. arXiv:1001.2070, Theorem A and definition of $A_k$.

[4] C. M. de la Cruz and M. A. Piza\~na. \href{https://xamanek.izt.uam.mx/map/sup/wcages/}{Weighted Cages, code and manual}, version 10. \href{https://xamanek.izt.uam.mx/map/sup/wcages/table.csv}{Results table}, consulted 26 December 2026.

[5] A. Dimitromanolakis. \href{https://www.cs.toronto.edu/~apostol/golomb/main.pdf\#page=26}{Analysis of the Golomb Ruler and the Sidon Set Problems, and Determination of Large, Near-Optimal Golomb Rulers}. Technical University of Crete, 2002. Table 2.2.

[6] S. Durocher, D. S. Gunderson, P. C. Li and M. Skala. \href{https://doi.org/10.1016/j.disc.2014.10.002}{Cycle-maximal triangle-free graphs}. \emph{Discrete Mathematics} 338 (2015), 274--290. \href{https://arxiv.org/pdf/1310.5172\#page=6}{Lemma 2.1}.

\textbf{Scope.} The examples establish nonuniqueness. The proof does not classify the minimizers. The comparison with [1,4] concerns the specified tables and makes no claim of priority. An \href{https://joshuawicoff.com/weighted-cage-48/}{optional verification script} checks the examples and the finite arithmetic.

\textbf{Contributions.} Joshua Wicoff directed the research. OpenAI GPT models developed the arguments and constructions, wrote and ran the checks, reviewed sources and drafted the manuscript. The checks were internal. No independent human verification is claimed. Original text is licensed under CC BY 4.0 and original code under MIT.
\par}

\end{document}